\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Fano matroid base ring is Koszul over every field},
 pdfauthor={Shiwei Chen},pdfsubject={Matroid base rings and linear resolutions}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newtheorem{cor}[lemma]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}

\newcommand{\gr}{\operatorname{gr}}
\newcommand{\AG}{\operatorname{AG}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\rk}{rk}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\cl}{cl}

\title[Koszulness of the Fano matroid base ring]{The Fano matroid base ring is
Koszul over every field}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 21, 2026}
\subjclass[2020]{Primary 13D02, 13F65. Secondary 05B35, 13P10, 52B20}
\keywords{Fano matroid, Koszul algebra, toric ideal, linear resolution,
integer lift, regular subdivision}

\begin{document}
\begin{abstract}
We prove that the standard graded base rings of the Fano matroid and
its dual are Koszul over every field. This settles Open Problem 6.2
of Backman, Cheung, Laso\'n, Liu and Micha\l ek and completes the
case of at most seven elements. We split the 28 bases into two
overlapping configurations. One has a Koszul filtration. On the
other we add two integer coordinates and prove that each projection
has a kernel with a linear resolution. The proof identifies these
kernels with monomial ideals and certifies their colons by Hilbert
series. We also prove preservation under relaxation of stressed subsets,
give quadratic Gr\"obner bases for Pappus and non-Pappus, and determine
the minimum number of interval lifts to a quadratic Gr\"obner basis
on the unsplit Fano configuration. An obstruction on the affine cube
limits the use of binary splits followed by two lifts. All finite
certificates admit exact integer verification.
\end{abstract}
\maketitle

\section{Introduction}

Let $M$ be a finite matroid on $E$ with basis set $\mathcal B$.
Over a field $k$ we give each generator of
\[
 k[M]=k\bigl[z\textstyle\prod_{e\in B}x_e:B\in\mathcal B\bigr]
\]
degree one. The variable $z$ can be omitted in positive rank.
Write $I_M$ for the kernel of the presentation by one variable per
basis. A standard graded algebra is Koszul if its residue field has
a linear resolution.

For the Fano matroid $F_7$, two independent results rule out a
quadratic Gr\"obner basis of $I_{F_7}$ in these variables
\cite[Theorem~2.8]{Backman}, \cite[Theorem~1.1]{DeLoera}.
The initial steps of the resolution computed in \cite[Section~6]{Backman}
nevertheless have the degrees required for Koszulness.
We prove that the linearity continues in every homological degree.

\begin{theorem}\label{thm:main}
For every field $k$ the standard graded base rings $k[F_7]$ and
$k[F_7^*]$ are Koszul.
\end{theorem}

This answers \cite[Open Problem~6.2]{Backman} affirmatively.
In particular the characteristic of $k$ need not coincide with that
of the binary representation used to label the matroid.

\begin{cor}\label{cor:small}
Over any field every matroid on at most seven elements has a Koszul
base ring. The same holds for any iterated matroid $2$-sum of such
matroids, with the distinguished elements neither loops nor coloops
at each step.
\end{cor}
\begin{proof}
Hayase, Hibi, Katsuno and Shibata \cite{Hayase} give quadratic
Gr\"obner bases for the other cases through seven elements. See also
\cite[Theorem~5.4]{Backman}. Apply Theorem~\ref{thm:main} and then
the $2$-sum equivalence of \cite[Theorem~4(ii)]{Chen} inductively.
\end{proof}

For context, Blum \cite{Blum} proved Koszulness results for diagonals
of bigraded algebras. The $2$-sum in \cite{Chen} matches two
multidegrees, according to whether a basis contains the distinguished
element on one side and omits it on the other. Shibata
\cite[Theorem~3.3]{Shibata} proved closure under $2$-sums for
quadratic generation and for quadratic Gr\"obner bases.

The general question of Herzog and Hibi \cite{HH} appears as Open
Problem~6.1 in \cite{Backman}. A positive answer would imply
generation of all $I_M$ by arbitrary quadrics, the quadratic form of
White's conjecture. White's exchange question \cite{White} prescribes
particular quadrics. Laso\'n and Micha\l ek \cite{LM} proved the
saturation result and the strongly base orderable case. Larson
\cite{Larson} gave a counterexample to generation by symmetric exchanges.
For recent positive results on classes of matroids see \cite{Ercan}.
Both \cite[Open Problem~6.1]{Backman} and the general quadratic form of
White's conjecture remain open.

\subsection*{Structure of the argument}
Theorem~\ref{thm:lift} identifies the kernel of forgetting a height
with an ideal generated by the lower endpoints of unit steps. It
reduces linearity to several variable quotients and one Hilbert
identity. A precedent for the use of linear resolutions of quadratic
ideals and change of rings is Caviglia's proof for the pinched
Veronese \cite{Caviglia}.

In the Fano proof, the two closed sides $L,R$ of a cut have 20 and
24 generators, respectively. The main difficulty is a single quotient
in a lift $B$ of $R$. We prove its linearity on a further lift $T$
and transport it to $B$. Different quotients can use different
orders. Sections~\ref{sec:descent}--\ref{sec:tower} give the complete
proof, independent of the subsequent obstructions. Section~\ref{sec:limits}
explains why the methods used on $L$ fail on $R$.
Sections~\ref{sec:faces}--\ref{sec:pappus} give general closure results
and two further quadratic orders. Sections~\ref{sec:three}
and~\ref{sec:cube} study the limitations of the lifts and splits.
The appendix gives the exact orders and a guide to the certificates.

\section{Forgetting an integer height}\label{sec:descent}

All algebras in the argument are commutative, connected and graded
over $k$. A graded module $N$ is $d$-linear if $\Tor_i(N,k)$ is
supported in internal degree $i+d$ for each $i$. This includes the
zero module. We use $N(-d)_j=N_{j-d}$ and write $H_N(t)$ for the
Hilbert series.

\begin{lemma}[Change of rings]\label{lem:change}
Let $A\to A'$ be a graded surjection with $2$-linear kernel.
If an $A'$-module $N$ is $d$-linear over $A$, it is $d$-linear
over $A'$. In particular Koszulness descends.
\end{lemma}
\begin{proof}
The action of $A'_+$ on $\Tor_q^A(A',k)$ vanishes since a lift in
$A_+$ acts trivially on $k$ and the scalar actions on Tor agree.
Use the graded homological change-of-rings spectral sequence
\[
 E^2_{p,q}=\Tor_p^{A'}(N,k)\otimes_k\Tor_q^A(A',k)
 \ \Longrightarrow\ \Tor_{p+q}^A(N,k).
\]
For $q>0$ the second factor has weight $q+1$ by the kernel sequence.
Choose the least $p$ with a class of weight $>p+d$ on row zero of
page two. No differential can enter this row. For $r\ge2$ the
target of a differential leaving it has indices $(p-r,r-1)$ and,
if present, weight at most $p-r+d+r=p+d$. The class would survive
to the abutment. This contradiction proves the upper bound. The
generators have degree $d$, so minimality gives the lower bound.
Take $N=k$ for the last assertion.
\end{proof}

Let $D$ consist of distinct integer columns on a degree-one
hyperplane, with degree understood as part of the data. For integer
heights $h_a$ put
\[
 S=\N\{(a,h_a):a\in D\},\qquad A=k[S],\qquad A'=k[\N D].
\]
The last coordinate is ignored by the grading. Write $X^v$ for a
monoid monomial, $\eps=(0,1)$ for the last unit vector, and $\pi$
for the projection $A\to A'$. Order the distinct members of
\[
 Q=\{q\in S_2:q+\eps\in S\}
\]
as $q_1,\ldots,q_m$. Set $U_i=(X^{q_1},\ldots,X^{q_i})$,
$U_0=0$, $U=U_m$. Let $C_i$ be the ideal generated by the variables
$X^b$ for $b\in S_1$ such that $b+q_i-q_j\in S_1$ for some $j<i$.

\begin{theorem}[Integer height descent]\label{thm:lift}
Suppose at least one of the following holds.
\begin{enumerate}
\item[(a)] If $v,v+j\eps\in S$ with $j>0$ integral, then
$v-q\in S$ for some $q\in Q$.
\item[(b)] The toric ideal of $D$ is generated by quadrics and the
heights above each exponent of degree two form an integer interval.
\end{enumerate}
Then $U\cong\ker\pi$ as graded $A$-modules. If in addition each $A/C_i$
is $0$-linear over $A$ and
\begin{equation}\label{eq:hilbert}
 H_A(t)-H_{A'}(t)=t^2\sum_{i=1}^m H_{A/C_i}(t),
\end{equation}
then $C_i=(U_{i-1}:X^{q_i})$ for every $i$, the kernel is $2$-linear,
and $A'$ is Koszul whenever $A$ is.
\end{theorem}
\begin{proof}
In the ambient Laurent ring multiply by $X^\eps-1$. On $U$ this
is the injective $A$-linear map
\begin{equation}\label{eq:map}
 X^v\longmapsto X^{v+\eps}-X^v
\end{equation}
into $\ker\pi$. Divisibility by a lower endpoint puts $v+\eps$ in $S$.
In each projected fibre the kernel is the coefficient sum-zero space.
In case (a), start at any lower point and successively advance by one
toward any specified higher point. The remaining gap decreases, so
telescoping gives every difference in this fibre.
In case (b) present both rings by the same polynomial ring. The
images in $A$ of the downstairs quadratic binomials generate the
kernel. Each is a sum of adjacent differences by the interval
hypothesis. This proves surjectivity in both cases.

The variable generators of $C_i$ lie in the indicated colon.
Multiplication therefore gives surjections
\[
 (A/C_i)(-2)\longrightarrow U_i/U_{i-1}.
\]
By the isomorphism just proved and \eqref{eq:hilbert}, the sum of
the dimensions of their kernels vanishes separately in every degree.
Each map is an isomorphism. The Tor sequences of this filtration
prove $2$-linearity of $U$. Apply Lemma~\ref{lem:change}.
\end{proof}

\begin{cor}[Two successive lifts]\label{cor:transfer}
Consider two projections $T\to B\to R$. Suppose the upper map
satisfies Theorem~\ref{thm:lift}, including the linearity and series
tests. Let $J$ be a variable ideal of $T$ containing both endpoints
of every generating difference \eqref{eq:map} for $T\to B$. If
$T/J$ is $0$-linear over $T$, then $B/\bar J=T/J$ is $0$-linear
over $B$, where $\bar J$ is the image of $J$. This supplies the
linearity test and Hilbert series for any such term in the lower map.
\end{cor}
\begin{proof}
The endpoint condition gives $\ker(T\to B)\subseteq J$.
Apply Lemma~\ref{lem:change} to the resulting $B$-module $T/J$.
\end{proof}

\section{Linearity tests and gluing}\label{sec:tools}

\subsection{Bar filtrations and variable ideals}
We recall two elementary tools, including the details needed when
different quotients use different orders. The normalized complex for
$\Tor^A(N,k)$ has terms $N\otimes A_+^{\otimes i}$, with differential
given by the first action and successive adjacent multiplications
with alternating signs. An increasing multiplicative filtration of
$A$ and a compatible filtration of $N$ induce a filtration by total
cost on this complex. Its associated graded is the bar complex for
$\gr A$ and $\gr N$, by the tensor product rule over a field. If the
filtrations are finite in each internal degree, the vanishing of any
bidegree of Tor for the graded objects lifts to the same vanishing
for the original objects. This follows by successive passage to the
homology of the filtered complex, or by removing the highest
filtration part of a cycle by a boundary. All filtrations below have
this finiteness, even for real costs of either sign.

We use the variable case of the Koszul filtration method
\cite{CTV,CRV}. A family of ideals generated by subsets of the variables
contains $0$ and the maximal homogeneous ideal. For each nonzero
member $I$ it provides a deletion $I=J+(x)$ with $x\notin J$ and
both $J$ and $(J:x)$ in the family. Then all the quotients are
$0$-linear. Indeed, use
\begin{equation}\label{eq:delete}
 0\longrightarrow A/(J:x)(-1)\xrightarrow{x}A/J
 \longrightarrow A/I\longrightarrow0
\end{equation}
and induct on homological degree, then on the number of generators
of $I$. The colon term enters one homological degree earlier. This
permits cycles among dependencies. In particular a polynomial ring
modulo quadratic monomials has this property for the family of
\emph{all} variable ideals. The colon is generated by $J$ and the
variables annihilating $x$, as one sees on the surviving monomials.

\subsection{Quadratic orders}
Use an integer cost $c_i$ on each generator $a_i$. Order monomials by
degree, then by total cost with smaller cost first, then by any
monomial order. In each fibre of unordered pairs including repetitions
require a unique cheapest pair. Replace any other pair by this one.
Termination follows by strict descent on a finite degree layer.
In the configurations used below the pair $(i,i)$ is forced, since
the original zero-one columns are distinct. Thus a monomial is
normal exactly when its support is a clique in the graph joining the
chosen distinct pairs. Its counting series is
\begin{equation}\label{eq:clique}
 P(u)=\sum_{\text{cliques }F}u^{|F|},\qquad u=\frac{t}{1-t}.
\end{equation}
The empty support contributes one. Each letter of a nonempty
support has arbitrary positive multiplicity.

\begin{lemma}\label{lem:orders}
Either of the following tests certifies a quadratic Gr\"obner basis.
\begin{enumerate}
\item[(i)] On each maximal clique $F$ the columns are independent,
and a linear form $\lambda_F$ equals $c_i$ on $a_i$ for $i\in F$
and is strictly smaller than $c_j$ on every other $a_j$.
\item[(ii)] The series \eqref{eq:clique} equals the Hilbert series
of the monoid algebra $A$.
\end{enumerate}
In either case $A$ is Koszul. If in each fibre the chosen pair meets
a set $C$ whenever some pair meets $C$, then $A/(C)$ is $0$-linear
over $A$ and its series counts the cliques disjoint from $C$.
\end{lemma}
\begin{proof}
In (i), any normal expression attains the lower bound on cost
supplied by a maximal clique containing its support. Two normal
expressions of the same exponent thus have the same cost. Equality
puts both in the first clique, where independence determines all
multiplicities. In (ii), the normal monomials span by termination,
so equality of dimensions proves independence. Either way, in every
fibre there is precisely one normal monomial. Reduction of any
binomial of equal exponents gives zero, which proves the
Gr\"obner basis assertion.

Filter by increasing cost. A product of normal monomials either
stays normal or drops strictly in cost. Thus $\gr A$ is presented by
the unchosen quadratic monomials. For the indicated $C$, a reduction
starting with a marked letter always retains some marked letter.
The initial ideal of $(C)$ in $\gr A$ is therefore the ideal on
the same letters. This proves the counting assertion. The Koszul
filtration for the quadratic monomial ring and the module bar
filtration give linearity for both $k$ and the indicated quotient.
\end{proof}

In particular, after the first order passes (i), further orders need
only reproduce its clique polynomial. We also use the usual
implication from a quadratic Gr\"obner basis to Koszulness for
arbitrary term orders. The same argument uses the finite ordered
monomials in each degree as filtration indices, with multiplication
of indices in place of addition of costs.

\subsection{Retractions}
We give a proof of the relative linearity needed for gluing and for
the face criterion in Section~\ref{sec:faces}.

\begin{lemma}\label{lem:retract}
Suppose $\rho:A\to F$ has a graded algebra section $s:F\to A$.
If $A$ is Koszul, then $F$ is Koszul and is $0$-linear over $A$.
\end{lemma}
\begin{proof}
The absolute bar complex of $F$ splits off that of $A$. For the
relative assertion take
\[
 C_j=F\otimes A_+^{\otimes j},\qquad
 P_i=F_+^{\otimes i}\otimes F.
\]
Here $C$ is the module bar complex for $\Tor^A(F,k)$ and $P$ is
the right bar resolution of $k$ over $F$. Use the horizontal
differential plus $(-1)^i$ times the vertical one in
$\operatorname{Tot}(P\otimes_F C)$. Since each $C_j$ is free over
$F$, taking horizontal homology first gives $k\otimes_F C$, the
absolute bar complex of $A$.

Column zero is a subcomplex isomorphic to $C$. A chain retraction
onto it is given on pure words by
\[
 ([b_1|\cdots|b_i]b)\otimes w\longmapsto
 (-1)^{i(i+1)/2}\bigl(b[s(b_i)|\cdots|s(b_1)]\bigr)
 \mathbin{\mathrm{sh}}w .
\]
The signed shuffle multiplies the two coefficients in $F$ and
interleaves the words with the signs of the permutations. To check
the formula, use sign $(-1)^j$ for the internal merge at boundary
$j$, sign $(-1)^i$ for the last action in $P_i$ and sign $+1$
for the first action in $C$. Reversing the first word sends $j$
to $i-j$ and its last action to a first action, giving exactly
the ratio $(-1)^i$ of consecutive prefactors. This uses $\rho s=1$.
In a shuffle the two terms merging a mixed adjacent pair cancel
by commutativity. For a merge within the first word, each preceding
letter of the second word contributes a sign both to the boundary
position and to the change of shuffle sign. For a merge within the
second word, its preceding and following letters from the first
word together contribute $(-1)^i$. The leading action has the same
two signs according to which word comes first. These are precisely
the total differential signs. The map is the identity on column zero,
so $\Tor^A(F,k)$ splits off the diagonal homology just computed.
\end{proof}

\subsection{Splitting a configuration}
An affine functional on the degree-one hyperplane extends additively
to exponents by homogenization. Call a cut by such a functional
$\sigma$ admissible if each pair of letters of strictly opposite
sign has a representation of the same sum by two letters on one
closed side. Let $L,R$ denote the algebras on the nonnegative and
nonpositive letters and $F$ the algebra on their common letters.

\begin{prop}\label{prop:split}
If the cut is admissible and $L,R$ are Koszul, the original
configuration algebra is Koszul. If both sides have quadratically
generated toric ideals, the original toric ideal is generated by
quadrics.
\end{prop}
\begin{proof}
Replacing a mixed pair strictly decreases the sum of absolute values
of the letter signs, since the new sum of absolute values is the
absolute value of their sum. Each degree layer of words is finite.
At termination all letters lie on the side determined by the total
sign, and only common letters occur if the total is zero. Thus the
two half monoids are exactly the weak sign parts of the original
monoid. Any binomial reduces to a relation on a single side. This
proves the assertion for quadratic generation.

Give the monomial of exponent $v$ filtration cost $|\sigma(v)|$.
The associated graded is $G=L\times_F R$. Indeed exactly products
of strictly opposite signs vanish, and the two projections to $F$
kill the strict letters. Both admit sections.

For the homological argument we use the following degree bound. If
$X\to Y$ is a graded map and an $X$-module $N$ has a resolution
with terms sums of $Y(-b_p)$ at step $p$, the degrees of
$\Tor_i^X(N,k)$ occur among those of
$\Tor^X_{i-p}(Y,k)(-b_p)$ for $0\le p\le i$. Tensor the
resolution with a free $X$-resolution of $k$. One order of
homology computes the desired Tor, and the other gives the bound
by subquotients.

By Lemma~\ref{lem:retract}, $J_R=\ker(R\to F)$ is $1$-linear
over $R$. In the sequence
\[
 0\longrightarrow J_R\longrightarrow G\longrightarrow L
 \longrightarrow0
\]
the action on $J_R$ factors through $R$. Prove $0$-linearity of
$L$ and $R$ over $G$ simultaneously by induction on Tor degree,
starting with their cyclic generators. For $i>0$ the above bound
applied to $J_R$ gives weights at most
$p+1+(i-1-p)=i$ in $\Tor_{i-1}^G(J_R,k)$, by induction for
$R$. This proves the bound for $L$ in degree $i$. Interchange
sides for $R$. Finally apply the bound to the linear $L$-resolution
of $k$, with $b_p=p$. Hence $G$ is Koszul, and the bar filtration
lifts the conclusion.
\end{proof}

\section{The Fano cut and the 20 generators}\label{sec:cut}

Label the nonzero vectors of $\F_2^3$ by the binary integers
$1,\ldots,7$. The lines are the triples of xor zero. Let $D$
now denote the 28 incidence columns of the remaining triples.
In all lists we order subsets lexicographically by their increasing
tuples and number the resulting columns from zero within each list.
For an exponent $x$ put $n=\sum_i x_i/3$ and
$\sigma(x)=x_1+x_2-n$. The cut has
\[
 \begin{array}{c|ccc}
 &L&R&F\\ \hline
 \text{condition}&\sigma\ge0&\sigma\le0&\sigma=0\\
 \text{letters}&20&24&16
 \end{array}
\]
and $4\cdot8=32$ strict mixed pairs. Each has a representation by
two common letters. In fact symmetric basis exchange of $1$ from the
basis containing both $1,2$ into the one containing neither gives
such a pair. We also test all 32 sums directly.

\begin{lemma}\label{lem:sparse}
Suppose the allowed $r$-sets on $N$ points are all except a family
$\mathcal H$ whose distinct members meet in at most $r-2$ points.
For $n\ge0$, sums of $n$ allowed incidence vectors are precisely the
integral solutions of
\begin{equation}\label{eq:slacks}
 \sum_i x_i=rn,\qquad 0\le x_i\le n,\qquad
 x(H)\le(r-1)n\quad(H\in\mathcal H).
\end{equation}
For $D$, the extra inequality $\sigma\ge0$ or $\sigma\le0$
gives the corresponding half monoid.
\end{lemma}
\begin{proof}
Necessity is immediate. For $n>0$ distribute the sorted multiset
with counts $x_i$ cyclically among $n$ rows. Each row has $r$
distinct elements because each block of equal elements has length
at most $n$. If a row is a forbidden $H$, some other row $Y$ must
contain at least two points outside $H$ by the bound on $x(H)$.
Fix $b\in Y\setminus H$ and exchange it with a point
$a\in H\setminus Y$. The new row $H-a+b$ is allowed since it
shares $r-1$ points with $H$. At most one choice of $a$ makes
$Y-b+a$ forbidden, so we can strictly decrease the number of
forbidden rows. This terminates. For $n=0$ use the empty word.
The last assertion follows from the mixed replacements.
\end{proof}

Consequently all lattice points in each dilation of the relevant
convex hull are obtained, since the displayed inequalities hold
on that dilation. In particular the Hilbert functions are Ehrhart
polynomials of degree at most $N-1$. For the Fano halves $N=7$.

\subsection{The variable filtration of the left side}
We give the certificate in a form which proves the colons in all
degrees. Write $a_i$ for the left columns. Use the additive vector
$f(x)$ of 22 slacks consisting of the seven $x_i$, seven $n-x_i$,
seven $2n-x(H)$ and $\sigma(x)$. On the group of exponents,
nonnegativity is equivalent to monoid membership by
Lemma~\ref{lem:sparse}.

A mask $m$ denotes the ideal on the variables whose indices have
bit one in $m$, with bit $i$ of value $2^i$. From a row $(m,i)$
delete $i$ and call the remaining index set $J$. The degree-one
colon indices are exactly
\begin{equation}\label{eq:single}
 C=\{b:a_b+a_i-a_j\in L_1\text{ as an exponent for some }j\in J\},
\end{equation}
where $L_1$ here denotes the set of left letters. Multiplication by
a monomial translates exponents injectively, so all tests are
termwise. For fixed $j\in J$ a monomial $X^w$ in $L$ satisfies
$X^{w+a_i}\in(X^{a_j})$ precisely when
\begin{equation}\label{eq:deficit}
 f(w)\ge (f(a_j)-f(a_i))_+
\end{equation}
componentwise.

The following finite procedure constructs the minimal elements in
the divisibility order for \eqref{eq:deficit}. Start with exponent
zero. Process the positive thresholds one at a time. Extend each
deficient generator by every possible letter positive on the current
row, continuing until the threshold is met. A multiple satisfying
that row has a complementary word containing such a letter whenever
the generator is deficient. Thus each adequate multiple is covered.
The deficit decreases strictly at each extension. Discard an exponent
if a one-letter predecessor lies in the monoid and satisfies all rows
processed so far. Any nonminimal element has such a predecessor,
by taking one letter from a nonzero difference. For each survivor
test that some letter indexed by $C$ divides it. This proves that
the entire colon is generated by \eqref{eq:single}.

\begin{prop}\label{prop:left}
The algebra $L$ has a Koszul filtration in its 20 displayed variables.
\end{prop}
\begin{proof}
The array \texttt{STEPS} in \texttt{fano\_data.json} specifies 192
nonempty masks and one deletion for each. Starting at $2^{20}-1$,
the two successors $J,C$ reach exactly those masks and zero. The
procedure above in \texttt{left\_proof} checks 191 distinct ordered
pairs $(i,j)$. Counting uses, there are $4238,3696,702$ minimal
generator tests in degrees $1,2,3$, respectively, and no others.
All pass.

For a second check, take the first row of maximum positive deficit,
branch over all letters positive on it, subtract their slack vectors
one letter per branch, and truncate negative deficits at zero.
Return the empty word when all deficits vanish. By the same
complementary word argument every relevant exponent is a multiple
of a returned prefix. The recursion terminates by decrease of the
sum of the deficits. After identifying equal prefix exponents in
each call, \texttt{prefix\_cover} checks 392056 uses of terminal
prefixes, of maximum degree five. Both computations give the colons
required in \eqref{eq:delete}.
\end{proof}

\section{Two lifts of the 24 generators}\label{sec:tower}

The right columns $a_i$ occur in the following order, with triples
written without separators.
\[
\begin{array}{c|rrrrrrrr}
 i&0&1&2&3&4&5&6&7\\
 &134&135&136&137&146&147&156&157\\
 i&8&9&10&11&12&13&14&15\\
 &234&235&236&237&245&247&256&267\\
 i&16&17&18&19&20&21&22&23\\
 &345&346&357&367&456&457&467&567
\end{array}
\]
Use two successive integer heights
\begin{equation}\label{eq:heights}
 b_i=(a_i,\one_{\{0,3,4,5\}}(i)),\qquad
 t_i=(b_i,1-\one_{\{4\}}(i)+\one_{\{7\}}(i)).
\end{equation}
Write $B=k[\N\{b_i\}]$, $T=k[\N\{t_i\}]$. The constant one
in the second height adds the degree. The maps are $T\to B\to R$.

\subsection{Hilbert series and orders}
Write $H_X(t)=h_X(t)/(1-t)^{r_X}$ and $P_X(u)=H_X(u/(1+u))$.
The polynomials $h_X$ have the following coefficient lists in
ascending order. The last column counts maximal cliques for the
first cost of each lifted algebra.
\begin{center}
\begin{tabular}{@{}ccclcc@{}}
\toprule
$X$ & $r_X$ & Pair sums & $h_X$ & Orders & Cliques\\
\midrule
$R$&7&212&$1,17,65,61,10$& &\\
$B$&8&228&$1,16,64,72,19$&6&172\\
$T$&9&240&$1,15,60,88,51,9$&8&224\\
\bottomrule
\end{tabular}
\end{center}
For $R$, the counts from \eqref{eq:slacks} and the right inequality
in degrees zero through seven are
\[
 1,\ 24,\ 212,\ 1076,\ 3895,\ 11270,\ 27832,\ 61104.
\]
The polynomial bound in Lemma~\ref{lem:sparse} makes the seven
positive degrees sufficient. Equivalently, the displayed series
has polynomial coefficients of degree at most six in the degree
index, and agrees at those values and at zero.

For $B$ and $T$, the first orders in Appendix~\ref{app:data} pass
Lemma~\ref{lem:orders}(i). Every maximal clique gives a square
matrix of absolute determinant three. Cramer's rule verifies the
strict inequalities after clearing denominators with their correct
signs. These are integer calculations on exponent vectors,
valid also when $\operatorname{char}k=3$. For every order on $X$
the full clique polynomial equals
\[
 P_X(u)=(1+u)^{r_X} h_X\bigl(u/(1+u)\bigr).
\]
Thus the lifted algebras are Koszul, and in particular $B$ has a
quadratic presentation independently of either projection.

\subsection{The upper projection}
Appendix~\ref{app:data} lists the ordered lower and upper representatives
of all the quadratic steps and the costs for their colons.
For $T\to B$ every pair fibre has an interval of heights. Together
with the quadratic presentation of $B$ this proves
Theorem~\ref{thm:lift}(b). There are 12 distinct lower endpoints.
For each step we recompute the variable part of the colon against
all earlier endpoints. Each quotient passes Lemma~\ref{lem:orders}
using its indicated order.

For a projection $X\to Y$, equation \eqref{eq:hilbert} becomes
\begin{equation}\label{eq:poly}
 (1+u)^2(P_X-P_Y)=u^2 S_{X,Y},\qquad
 S_{X,Y}=\sum_i P_{X/C_i}.
\end{equation}
In the upper calculation the quotient sum has coefficient list
\[
 S_{T,B}\colon\quad
 12,\ 188,\ 1176,\ 4004,\ 8344,\ 11172,\ 9688,\ 5276,\ 1644,\ 224 .
\]
Substitution gives \eqref{eq:poly} coefficient by coefficient.
The upper kernel is therefore $2$-linear.

The essential transfer uses the set
\[
 C_*=\{4,5,6,7,12,13,14,20,21,22,23\},
 \qquad \text{mask }15757552.
\]
Each of the 24 endpoints of the upper differences has a
representation meeting $C_*$. The last cost on $T$ passes the
marked pair test for $C_*$ itself, with quotient polynomial
\[
 P_{T/(C_*)} \colon\quad 1,\ 13,\ 60,\ 140,\ 185,\ 141,\ 58,\ 10.
\]
By Corollary~\ref{cor:transfer} this is also the series of
$B/(C_*)$, which is $0$-linear over $B$.

\subsection{The lower projection}
We establish Theorem~\ref{thm:lift}(a) without assuming quadratic
generation downstairs. Use the following linear forms on $B$,
given as rows.
\[
\begin{pmatrix}
0&0&3&3&0&0&0&-3\\
1&1&1&1&-2&1&1&-3\\
1&1&1&4&1&-2&1&-3\\
2&-1&2&2&-1&2&-1&-3\\
2&2&-1&2&-1&-1&2&-3\\
3&0&0&0&0&0&0&-3
\end{pmatrix}.
\]
All 144 evaluations on the columns are nonnegative. If $v+j\eps$
exists with $j>0$, every row is positive on $v$. In any expression
of $v$ some subset of its letters must hit all rows, where hitting
means positive evaluation. An inclusion-minimal such subset uses
no repetition and has a private row for each member. To enumerate
these subsets, start with the empty set. For each row adjoin one
of its hitting letters in all possible ways and retain the
inclusion-minimal results. This is exhaustive by induction since a
set meeting the old and new rows contains an old minimal set and a
letter meeting the new row, possibly already in that set.

There are exactly 69 minimal sets, comprising 22 pairs, 43 triples
and 4 quadruples. For every one, its sum minus one of the 16 lower
endpoints belongs to the monoid layer of degree zero, one or two,
respectively. The factorization witnessing divisibility may differ
from the selected letters. The test proves (a) in every degree.

Fifteen colon quotients pass the marked test on $B$. The twelfth
step in the listed order has mask $15757552$ and uses the transfer
just proved. The result is
\[
 S_{B,R}\colon\quad
 16,\ 204,\ 1050,\ 2922,\ 4880,\ 5056,\ 3194,\ 1130,\ 172.
\]
This gives the second exact identity \eqref{eq:poly}.
The lower kernel is $2$-linear and $R$ is Koszul.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Apply Proposition~\ref{prop:split} to the cut of Section~\ref{sec:cut},
using Proposition~\ref{prop:left} and the preceding descent.
Complementation in degree $n$ sends $x$ to $n\one-x$.
This is an additive graded bijection to the dual monoid, with the
same formula for its inverse.
\end{proof}

\subsection{Multidegrees and two sensitivity checks}
We record a separate test of the identities. In each degree $n=2$
through $5$, attach to every exponent the set of all its possible
last letters by adding one letter to the preceding layer. For
every $q_i$ the multiples $q_i+w$ with no divisor of $w$ in $C_i$
are exactly the multiples left after subtracting the multiples of
earlier $q_j$. Their disjoint union is precisely the set of lower
endpoints at degree $n$. For each downstairs exponent $x$ the
count above $x$ equals $|\pi^{-1}(x)|-1$, using $\pi$ also for
the monoid map. The lists below count $x$ with dimensions
$0,1,2,\ldots$ in this order.
\begin{center}
\begin{tabular}{@{}clrlr@{}}
\toprule
$n$& $T\to B$ & Total & $B\to R$ & Total\\
\midrule
2&$216,12$&12&$196,16$&16\\
3&$1094,184,2$&188&$878,192,6$&204\\
4&$3873,1188,88$&1364&$2771,995,128,1$&1254\\
5&$10851,4768,855,22$&6544&$7019,3336,855,60$&5226\\
\bottomrule
\end{tabular}
\end{center}
The all-degree argument uses \eqref{eq:map} and \eqref{eq:poly}.
For example, interchanging steps twelve and thirteen of $B\to R$
and recomputing the variable colons gives a predicted kernel
dimension of 1256 in degree four. The two excess terms occur at
the new twelfth step, with degree-two multipliers
\[
 (2,0,1,1,0,1,1,2),\qquad (1,0,1,1,0,2,1,1).
\]
Both belong to the full colon and have no divisor in its variable
part. As a separate test, replace the second height in
\eqref{eq:heights} by the indicator of mask $9453648$. In one
$B$-fibre the pairs $(9,15)$ and $(11,14)$ now occur at consecutive
heights, each with unique representation at its own height. Only
the second meets $C_*$. Their difference survives in the upper
quotient, so the transfer fails.

Finally, the reciprocal $1/H_{k[F_7]}(-t)$ gives the Betti numbers
of $k$ by linearity and the Euler characteristic of its resolution.
The first five are $1,28,518,8463,133343$, in agreement with
\cite[Section~6]{Backman}.

\section{Two obstructions on the right side}\label{sec:limits}

For background on the distinction between quadratic orders and
Koszul filtrations see \cite{Berghofer}. We restrict the filtration
question here to the specified toric generators.

Here a lattice subdivision is \emph{flag} if every set of vertices
pairwise lying in common cells lies in one cell. It is proper if
there is more than one maximal cell. For a polytope $P$ the full
Ehrhart ring uses all $(x,n)$ with $n\ge0$ and $x\in nP\cap\Z^N$.
We keep the inherited lattice throughout.

\begin{theorem}\label{thm:right}
The right algebra $R$ admits no Koszul filtration by single-variable
deletions in its given variables. Its polytope admits no proper
regular flag lattice subdivision in which all maximal cells have
Koszul Ehrhart rings, over any field.
\end{theorem}

\subsection{Variable deletions}
For a proposed deletion $I=J+(x_i)$ let $C$ be the variable part
of $(J:x_i)$. Reject the deletion if in degree two or three some
monomial $w$ satisfies $wx_i\in J$ and $w\notin(C)$. Also, $(C)$
must be linearly presented if it belongs to the filtration,
by \eqref{eq:delete}. At each exponent of weight three form the
graph on its divisors in $C$, joining two when they divide a common
degree-two divisor. The relation space in that exponent is the
coordinate sum-zero space on the vertices. Products of linear
relations span exactly the edge differences. A disconnected
nonempty graph obstructs linear presentation.

The calculation \texttt{reject\_single\_deletions} applies both tests
to every ordered removal from a two-variable ideal. Only four
unordered pairs pass in at least one direction. For each of these,
every proposed addition of a third variable fails the first test
for deletion of that variable. A path down from all variables would
have passed through such a step. This proves the first assertion
of Theorem~\ref{thm:right}.

\subsection{Necessary constraints on cells}
Every zero-one polytope has only its vertices as lattice points.
Koszulness of a full cell ring implies degree-one generation and a
quadratic presentation. Indeed the first Tor of $k$ records
indecomposable generators. After choosing them, the second Tor
records the relations in the tensor algebra modulo left and right
positive-degree multiples. This follows by writing each relation
by its last letter to obtain the first syzygies of the augmentation
ideal. Passing to the polynomial presentation removes commutators.

Let $e_{ij}$ say that $i,j$ lie in a common cell, with $e_{ii}$
true. A word is active when all its pairs are true. In a flag
subdivision this means precisely that its support lies in one
cell. For a sum $w$ of $n$ vertices, choose a maximal cell containing
$w/n$. Generation gives a representation inside it. A lower
supporting affine function of the cell gives a lower bound on the
cost of every representation, with equality precisely for those
contained in the cell. Consequently all active representations
have minimum cost and are contained in \emph{every} maximal cell
through $w/n$. This argument works for arbitrary real heights.

The Boolean formula used below imposes the following consequences.
\begin{enumerate}
\item Each pair fibre has an active pair. Singletons are forced.
Some pair is inactive, since otherwise flagness puts all vertices
in one cell.
\item Active pairs of equal sum have the same common neighbours.
A common neighbour gives a cell containing the first pair and that
neighbour. The equality argument puts the second pair in this cell.
\item Every cubic fibre has an active triple. For two disjoint active
triples of equal sum, each shares a letter with another active triple
in the fibre. Indeed all active triples lie in one maximal cell
through the average. Quadratic generation connects them by moves
retaining one letter. In general, in a fixed fibre the span of
multiples of binomial moves is exactly the span of edge differences
in the graph of those moves, which proves this connectivity criterion.
\item For distinct pairs $p,q$ of equal sum put
$v(p,q)=\one_q-\one_p$ in the free lattice of multiplicities on
the 24 letters. If $p$ is active, the scalar product with the
cost vector is nonnegative, and positive if $q$ is inactive.
For each of the 496 unordered triples of distinct such vectors
summing to zero, simultaneous activity of the three first pairs
forces activity of all three second pairs.
\end{enumerate}

\subsection{The homological clauses}
For a subset $U$ of the columns and an exponent $w$ in its monoid,
write $n=\deg w$. In the reduced bar complex at $w$ let $c(w)$ be
the Euler characteristic with positive sign at the top degree $n$.
Partitioning words by the degree and exponent of the first entry
gives
\[
 c(0)=1,\qquad c(w)=
 \sum_{j=1}^n(-1)^{j+1}
 \sum_{\substack{v\in jU\\ w-v\in(n-j)U}} c(w-v),
\]
where $jU$ consists of distinct sums. Columns of the top boundary
are ordered generator words, rows are words after one adjacent
merge. A row has one degree-two entry, so its sign is constant.
The verifier uses row additions and sign changes with unit pivots
only. Thus its rank calculation holds in every characteristic.

\begin{center}
\begin{tabular}{@{}rrcrrrrr@{}}
\toprule
$n$ & Mask $U$ & $w$ & Words & Rank & Nullity & $c(w)$ & Extensions\\
\midrule
4&15757424&1103223&120&110&10&9&2\\
4&9211530&1230123&120&110&10&9&3\\
5&9211534&2230224&960&932&28&27&2\\
4&5402725&2113221&120&110&10&9&9\\
5&15790304&2103333&960&932&28&27&1\\
\bottomrule
\end{tabular}
\end{center}

The exponent digits are in ground-set order. In each row top
homology exceeds $c(w)$, so some off-diagonal homology is present.
If $U$ is active, a maximal cell containing it must have a
representation of $w$ using extra letters. Otherwise every bar
word of the cell at $w$ can be refined by degree-one generation,
and the concatenated refinement must use only $U$. Hence the
entire complex agrees with the defective one.

Enumerate all representations of $w$ on the 24 letters and take
the inclusion-minimal nonempty supports $Q$ outside $U$.
The last column counts these. Writing $K(V)$ for the conjunction
of all pairs in $V$, impose
\[
 K(U)\ \Longrightarrow\ \bigvee_Q K(U\cup Q).
\]
The use of whole representations is essential here. Apply also
the eight binary linear relabellings preserving $\{1,2\}$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:right}]
The function \texttt{build\_formula} reconstructs these necessary
conditions. A conjunction gate $g$ for terms $y_i$ is imposed by
the clauses $\neg g\lor y_i$ and $g\lor\bigvee_i\neg y_i$.
With a pinned true variable, the resulting formula has 1613
variables and 16714 clauses. The file \texttt{chart24.rup}
contains 2444 further clauses, ending with the empty clause.
For each, the verifier falsifies its literals and propagates
unit clauses of the preceding formula to a contradiction. Each
addition is therefore a logical consequence. The empty clause
excludes every proposed subdivision. The homology calculations
used here are on restricted configurations only.
\end{proof}

\section{Face ideals and relaxation}\label{sec:faces}

There is a second way to obtain linearity of a height kernel. It
uses intersections of faces and gives statements independent of the
size of the configuration.

\begin{theorem}[Face intersections]\label{thm:face}
Let $A=k[S]$ be Koszul. For a nonempty finite list of exposed faces
of the cone of $S$, let $J_i$ be the ideals spanned by monomials
outside the respective faces. Suppose $U=\bigcap_i J_i$ is generated
in degree two, allowing $U=0$. For $q\ge0$ form the cochain complex
\[
 V_q^p=\bigoplus_{|I|=p+1}
 \Tor_q^A\left(A\Big/\sum_{i\in I}J_i,k\right),
 \qquad p\ge0,
\]
with the alternating maps induced by quotients. Then $U$ is
$2$-linear if and only if $H^p(V_q)=0$ for all $p\ge2$ and all
$q$. In particular, for at most two faces the linearity is automatic.
When $U$ is the ideal of lower endpoints in
Theorem~\ref{thm:lift}(a) or (b), this characterizes linearity of
the kernel.
\end{theorem}
\begin{proof}
Form the analogous complex of quotients before applying Tor,
augmented on the left by $A/U$. In a monoid exponent this is the
augmented simplex on the faces containing the exponent, or zero
if no face contains it. It is therefore exact. A sum of the face
ideals cuts out the intersection face. The corresponding quotient
has a section given by inclusion of face monomials, so it is
$0$-linear over $A$ by Lemma~\ref{lem:retract}.

Tensor the unaugmented complex with a graded free resolution of $k$
over $A$, with total homological index $q-p$. Taking cohomology
first gives $\Tor^A_{q-p}(A/U,k)$ in total degree $q-p$.
Taking vertical homology first gives the displayed $V_q^p$ in
internal degree $q$. After the horizontal differential all further
differentials change $q$ and must vanish by internal degree. The
horizontal range is finite, so the spectral sequence converges.
The excess of internal over homological degree on the resulting
graded pieces is $p$. Thus the asserted vanishing is equivalent to
excess at most one for $A/U$. The exact sequence of $U\subseteq A$
and the degree-two generation hypothesis give precisely
$2$-linearity of $U$.
\end{proof}

For example, in the lower Fano projection the six forms of
Section~\ref{sec:tower} are positive on every lower endpoint.
Conversely their simultaneous positivity implies divisibility by a
lower endpoint by the hitting set calculation. They describe $U$
as an intersection of six face ideals. With this many faces there
are still higher cohomology conditions, which the direct proof by
colons avoids.

\begin{cor}[Recording a ground pair]\label{cor:pair}
For distinct ground elements $e,f$ of any matroid append the height
$h(B)=1-\one_{\{e,f\}\subseteq B}$ to its bases, with the indicator
equal to one when the inclusion holds. If the lifted algebra is
Koszul, the projection kernel is $2$-linear and the original base
ring is Koszul. Quadratic generation upstairs alone implies
quadratic generation downstairs.
\end{cor}
\begin{proof}
For a lifted exponent $(x,h)$ of degree $n$ the numbers of factors
meeting the pair in two and zero elements are, respectively,
\[
 c_+=n-h,\qquad c_-=n-x_e-x_f+c_+.
\]
Both are nonnegative additive forms. Increasing the height by one
decreases each count by one. If both are positive, symmetric basis
exchange of $e$ from a factor containing the pair into one avoiding
it gives two factors meeting it once. This advances the height by
one on a quadratic divisor. Thus condition (a) holds, and the
monomial ideal in \eqref{eq:map} is exactly the intersection of the
two positive-support ideals. Apply Theorem~\ref{thm:face} and
Lemma~\ref{lem:change}. If a strict side is empty the kernel is zero.
For quadratic generation, adjoin lifts of the adjacent differences
to the quadratic presentation upstairs, using \eqref{eq:map}.
\end{proof}

This exchange need not preserve a previous height. For instance,
after recording joint membership of $1,2$ in the Fano configuration,
the pair $125,345$ has a unique representation. Both factors must
contain $5$ and one must contain $1,2$. The two factors meet
$\{3,4\}$ in zero and two points.

\begin{cor}[Restoring one basis]\label{cor:restore}
If the configuration obtained by removing a single basis $a$ of a
matroid has a Koszul ring, restoring $a$ preserves Koszulness.
More generally this holds for a family of equal-size subsets if,
for every other member $b$ with $d(b)=|b\setminus a|\ge2$, the
pair $a,b$ can be replaced at equal sum by two retained members.
\end{cor}
\begin{proof}
Use height zero on $a$ and one elsewhere. Upstairs the number of
copies of $a$ is determined by the height and the degree, so this is
a polynomial extension of the retained ring, hence Koszul by
tensoring resolutions. The empty retained family has ring $k$.
For a lifted exponent $(x,h)$ in degree $n$ consider the two forms
\[
 n-h,\qquad \sum_{i\notin a}x_i-h .
\]
They are nonnegative, and both decrease upon increasing $h$.
Simultaneous positivity means there is a copy of $a$ and a factor
at distance at least two. The assumed replacement gives a quadratic
unit step. In a matroid symmetric basis exchange supplies the
replacement, since neither new basis can be $a$. Apply the same
two-face argument as in Corollary~\ref{cor:pair}.
\end{proof}

\subsection{Stressed subsets in arbitrary rank}
Let $M$ have rank $r$. A subset $H$ of rank $s$ is stressed if
$M|H$ and $M/H$ are uniform. Relaxation adjoins all $r$-sets
meeting $H$ in more than $s$ elements. We use the definition and
the matroid theorem of Ferroni and Schr\"oter
\cite[Definitions~3.7 and 3.13, Theorem~3.12]{FS}.

\begin{theorem}\label{thm:relax}
In every rank, relaxation of a stressed subset preserves Koszulness
of the base ring over the given field. It also preserves quadratic
generation of the toric ideal.
\end{theorem}
\begin{proof}
Cut the relaxed configuration by $x(H)=s$ in degree one.
The lower side is the original basis set. The upper side consists
of all $r$-sets meeting $H$ at least $s$ times. Indeed every set
meeting $H$ exactly $s$ times is the union of a basis of the
uniform restriction and a basis of the uniform contraction.

Take a strict mixed pair $B,C$ with $u=|B\cap H|<s<v=|C\cap H|$.
Let $Y=(B\cap C)\setminus H$. Its size is at most $r-v<r-s$,
so $Y$ is independent modulo $H$. Since $C\cap H$ spans $H$,
in the original matroid we have
\[
 \rk((C\cap H)\cup Y)=s+|Y|>u+|Y|
 \ge \rk((B\cap H)\cup Y).
\]
Hence some $e\in C\cap H$ lies outside $\cl((B\cap H)\cup Y)$.
The fundamental circuit of $e$ in $B+e$ contains a point
$b\in B\setminus(H\cup C)$, since otherwise that closure would
contain $e$. Then $B-b+e$ is an original basis and $C-e+b$
is in the upper side. Their counts are $u+1,v-1$. Repeat until
one count reaches $s$. This proves admissibility.

For the upper side order the ground elements with $H$ first.
Sort the union of two sets with multiplicities and distribute its
entries alternately. Repetitions separate, and both rows still meet
$H$ at least $s$ times. To realize this operation by an order, let
$p_i$ be the number of elements of a row in the first $i$ positions
of the ground order. Give a row lexicographic costs
\[
 \left(\sum_i p_i^2,\ -\left(\sum_i p_i\right)^2\right).
\]
Compare total costs after degree and break ties by a monomial
order. The alternating pair minimizes the imbalance at every
prefix simultaneously, hence minimizes the first cost. Among
these minima, the second cost maximizes the absolute difference
of the two sums of prefix counts. Thus every odd prefix total
has its extra unit in the same row. This determines a unique
unordered pair.

In a word with every pair sorted, all prefix vectors are comparable
componentwise, with range at most one in each coordinate. Arrange
them in decreasing order. In each coordinate the sum now determines
all entries, and successive differences recover the sets. This
proves uniqueness in every degree and gives a quadratic Gr\"obner
basis on the upper side. Proposition~\ref{prop:split} proves both
claims. The proof includes one-sided cuts and the case of an empty
set of new bases.
\end{proof}

This includes relaxation of a circuit-hyperplane. The direction
of the theorem does not yield a deduction for arbitrary sparse
paving matroids by starting with the uniform matroid.

\section{Quadratic orders on nine points}\label{sec:pappus}

On $a,b,\ldots,i$ take the Pappus forbidden triples
\[
 abc,\ def,\ ceg,\ bfg,\ cdh,\ afh,\ bdi,\ aei,\ ghi .
\]
For non-Pappus omit $def$ from this list. Thus the numbers of
generators are 75 and 76. These conventions agree up to labelling
with the usual two matroids. For example $abc$ and $def$ are
the two lines of the Pappus configuration and $g,h,i$ are the
successive intersections of the cross lines in the displayed list.

\begin{theorem}\label{thm:pappus}
In the original toric variables both Pappus and non-Pappus admit
quadratic Gr\"obner bases. In particular both base rings are Koszul
over every field.
\end{theorem}
\begin{proof}
We verify the full Hilbert series independently of the proposed
orders. For a configuration as in Lemma~\ref{lem:sparse} with
$m$ forbidden sets and $0<r<N$, the number of exponents in degree
$n$ is
\begin{align*}
 &\sum_{\substack{0\le j\le N\\j(n+1)\le rn}}
 (-1)^j\binom Nj\binom{rn-j(n+1)+N-1}{N-1}\\
 &\hspace{20mm}{}-m\sum_{a=0}^{n-1}
 \binom{a+r-1}{r-1}\binom{a+N-r-1}{N-r-1}.
\end{align*}
The first sum imposes the coordinate caps by inclusion-exclusion.
A violation on $H$ has outside sum $a<n$ and total deficit $a$
from the caps on $H$. These choices give the second sum.
Two violations cannot coexist since
$x(H)+x(H')\le rn+(r-2)n$. The forbidden triples in both lists
meet the intersection bound.

Use the costs \texttt{Pappus} and \texttt{nonPappus} in
\texttt{frontier.json}, in lexicographic order of the allowed triples.
In each case every pair fibre has a unique cheapest pair. Enumeration
of its graph gives the following coefficients $f_j$ of \eqref{eq:clique}.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
$j$&0&1&2&3&4&5&6&7&8&9\\
\midrule
Pappus&1&75&1308&9055&32166&65808&81009&59418&23976&4104\\
Non-Pappus&1&76&1326&9163&32492&66378&81615&59806&24114&4125\\
\bottomrule
\end{tabular}
\end{center}
For $n>0$ the number of normal words is
$\sum_{j=1}^9 f_j\binom{n-1}{j-1}$, a polynomial of degree at most
eight. The formula for the monoid has the same degree bound by
Lemma~\ref{lem:sparse} and Ehrhart polynomiality. The verifier
compares the values for $n=1,\ldots,9$ and the units at zero.
Lemma~\ref{lem:orders}(ii) finishes the proof.
\end{proof}

\section{The minimum number of heights on the whole configuration}
\label{sec:three}

We now keep all 28 generators together. For a finite configuration
consider a tower obtained by appending one integer coordinate at a
time. At every step require the heights above each old pair sum
to form an interval of integers. Require the intermediate algebras
to be quadratically presented. At the top ask for a quadratic
Gr\"obner basis in the variables indexed by the original letters.
A height is redundant if it is the restriction of a linear form
on the preceding columns. It can be omitted because it leaves
all equalities of sums unchanged.

\begin{theorem}\label{thm:three}
For the unsplit Fano configuration the minimum number of nonredundant
heights under these hypotheses is three. The lower bound holds
for every matroid with an $F_7$ or $F_7^*$ minor. In the three-height
example each projection kernel is generated by adjacent quadratic
differences, but two of them have nonlinear first syzygies.
\end{theorem}

The assumptions on the intermediate rings hold in particular for
successive applications of Theorem~\ref{thm:lift} starting at a
quadratic Gr\"obner basis. Condition (a) forces the interval property
on pairs. In either case the kernel generators together with the
upstairs relations give quadratic generation downstairs. We impose
no condition on heights with gaps in the following argument beyond
excluding them from the class of towers being studied.

\subsection{Bounding the search}
At a quadratically presented configuration $d$ on $m$ letters the
integral relation lattice is generated as a group by pair moves.
Indeed the positive and negative parts of a relation are connected
by such moves in their fibre. On any move in a pair fibre of size
$b$, an interval height takes a difference in $[1-b,b-1]$. This
gives only finitely many possible evaluations, and heights with
the same evaluations differ by a linear form. Each nonredundant
height raises the rank, giving a depth bound $m-\rk(d)$.
For the finite search below we use just the size-two fibres to
obtain branching bounds and verify coverage directly.

For a size-two fibre $\{ab,ce\}$ an interval height satisfies
\begin{equation}\label{eq:pairbound}
 |h_a+h_b-h_c-h_e|\le 1.
\end{equation}
For the first height take anchors $0,1,2,3,4,8,12$ in $D$. For
the second height add the index 20 in type 20 below and index 5
in the other types. Every corresponding square matrix has absolute
determinant three. All columns lie in the index-three sublattice
where the first seven coordinates sum to a multiple of three.
Consequently the anchors span this lattice over $\Z$. Subtracting
the linear form agreeing with the height on the anchors normalizes
them to zero, preserves integrality on all letters and leaves all
fibre equalities and future choices unchanged.

With these anchors, apply \eqref{eq:pairbound} when just one index
is unassigned. It gives three consecutive possible integers.
Intersect all available ranges for that index. The calculation
\texttt{ternary\_search} verifies that the indices can be ordered
so that every new index has at least one such constraint, and
that every two-pair relation is covered. Enumerate the ranges and
also test intervals on larger fibres. Whenever all letters of a
cubic fibre are assigned, group its triples by the new height sum.
In each group join triples having a common letter. Disconnection
rules out quadratic generation by the fibre argument of
Section~\ref{sec:limits}. A fibre with a common letter in all
triples automatically passes. These are necessary tests only.

Exactly 547 normalized first heights remain, including zero.
Act on the others by $\GL(3,2)$, sign reversal and renormalization.
The representatives in \texttt{FIRST} are named by the number of
size-two fibres whose two sums are separated. Type 20 is the
indicator of bases containing $\{1,2\}$. The computation constructs
all 168 relabellings from ordered binary bases and compares disjoint
orbits with the entire first list. For the second search we use
the representatives of Appendix~\ref{app:data} before normalization.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Type & First orbit & Second heights including zero & Nonzero modulo sign\\
\midrule
20&42&265&132\\
23&168&149&74\\
28&168&111&55\\
36&168&9&4\\
\bottomrule
\end{tabular}
\end{center}

For each of the 265 representatives in the last column taken
together the lifted columns have rank nine. The formal pair
differences on the 28 variables have rank 19 modulo two.
This gives a lower bound of 19 over $\Q$, hence they span the
whole rational relation space. Its intersection with $\Z^{28}$
is the integral kernel of the configuration matrix. Thus identical
pair systems up to relabelling give identical toric ideals up to
that relabelling. We use the lexicographically least list of
unordered pair equalities over the 168 permutations. This gives
80 lists. The verifier matches a certified representative to each
one, without needing a complete isomorphism test.

\subsection{Excluding zero, one and two heights}
With no effective height the assertion follows from
\cite[Theorem~2.8]{Backman} or \cite[Theorem~1.1]{DeLoera}.
At one height the type 20 configuration has $R$ as its face at
height zero. We exclude a quadratic order on $R$ and on the three
other first lifts. The same test excludes all 80 systems at two
heights.

Here are the details of the test. For every unordered pair $p$ in a
nonsingleton fibre introduce an atom $z_p$ saying that $p$ is the
least word in its fibre under the proposed monomial order. A singleton
is always least. In the presence of a quadratic Gr\"obner basis, a
word all of whose pairs are least must be standard. Indeed each
nonleast pair is the leading term of a binomial and the least pair
cannot be a leading term. This last fact follows by collecting terms
in each monoid exponent. A quadratic initial ideal now gives the
assertion in every degree. The following clauses suffice.
\begin{enumerate}
\item[\texttt{p}] A specified nonsingleton pair fibre contributes
the disjunction of its atoms.
\item[\texttt{w}] For distinct words of the same exponent, at least
one constituent pair must fail to be least. Use the disjunction of
the negated atoms from both words, omitting singletons. The words
in the certificate have degrees two through four.
\item[\texttt{f}] Take comparisons $p_j<q_j$ of distinct pairs in
the same respective fibres, and positive integers $m_j$ with
\[
 \sum_j m_j\bigl(\one_{p_j}-\one_{q_j}\bigr)=0
\]
in the free lattice on the letters. Here $\one_p$ records
multiplicities. If all $p_j$ were least, multiplying the comparisons
with the indicated powers would make a monomial strictly smaller
than itself. This gives the clause $\bigvee_j\neg z_{p_j}$.
\end{enumerate}
Thus the test applies to every monomial order, without restricting
the size or form of a cost vector.

In \texttt{ceiling.json} the 84 proofs together contain 13622 input
clauses and 9699 deductions. The routine \texttt{impossibility}
reconstructs each input clause. To check a deduction, falsify its
literals. Each cited earlier clause except the last must have just
one remaining literal, which is then forced. The final cited clause
must be false. This proves the deduction by contradiction. Each of
the 84 lists ends in the empty clause.

To justify the face argument, expose a face by a nonnegative form
vanishing there. At every stage the same form, ignoring the added
coordinates, forces all representations of a face sum to use only
face letters. Pair intervals therefore restrict unchanged. Paths of
quadratic moves and reductions to standard words restrict as well.
This proves inheritance of quadratic generation and of a quadratic
Gr\"obner basis. A restricted height can become redundant.

A matroid deletion of a noncoloop amounts to fixing its coordinate
to zero and a contraction of a nonloop to fixing it to one on the
bases. For loops and coloops use their forced coordinates. Omitting
fixed coordinates preserves equality of sums of a given degree.
These operations realize minors by successive faces. Complementation
also preserves all same-degree fibres, including after copying any
heights onto the complementary bases. The lower bound follows for
every matroid with either of the stated minors.

\subsection{A tower with three heights}
The file \texttt{three.json} consists of the lifted letters, a cost
vector and three lists of linear forms. The letters begin with $D$
in its original order. The first height is the type 28 representative
plus two. At the top the pair minima are unique, and all 1081
maximal cliques have determinant of absolute value three with strict
lower supports. The clique coefficients are
\[
 1,\ 28,\ 316,\ 1931,\ 7180,\ 17174,\ 27015,\ 27805,\
 18031,\ 6686,\ 1081 .
\]
This proves the top Gr\"obner basis assertion by
Lemma~\ref{lem:orders}(i).

At each projection let $d$ be the current number of coordinates.
Each supplied form $f$ is nonnegative on the current letters and has
last coefficient $f_d<0$. Thus $v+j\eps\in S$ for some integer
$j>0$ forces $f(v)\ge -f_d$ for every row. The thresholds can
require repeated letters. The function \texttt{three\_cover}
processes the rows one at a time, starting with the empty multiset.
Extend each deficient multiset in all ways by a letter positive on
the new row until the threshold is reached. Then retain only those
multisets for which each single deletion violates a processed row.
Every adequate multiset contains a previous minimal one and, so long
as it is deficient, supplies a positive letter among the remaining
factors. Induction gives precisely the new minimal multisets. The
strict decrease of the integral deficit ensures termination.
\begin{center}
\begin{tabular}{@{}crrrr@{}}
\toprule
Projection & Rows & Minimal multisets & Maximum size & $|Q|$\\
\midrule
$8\to7$   &4 &112&4&35\\
$9\to8$   &27&354&7&26\\
$10\to9$  &17&326&6&17\\
\bottomrule
\end{tabular}
\end{center}
For the sum of each minimal multiset of size $a$, subtract each
candidate $q\in Q$ in turn. At least one remainder occurs among
the sums of $a-2$ letters. This certifies Theorem~\ref{thm:lift}(a)
in every degree. Thus adjacent quadratic differences generate each
kernel. Projecting the upstairs relations and adjoining these
quadrics proves quadratic generation at every stage. This establishes
the upper bound in Theorem~\ref{thm:three}.

\begin{proof}[Nonlinear syzygies in Theorem~\ref{thm:three}]
Order $Q$ from zero by the lexicographically first pair representing
each exponent. For each of the following degree-four exponents $w$
take as vertices the indices of $q$ with $w-q\in S_2$. Join two
vertices when both divide a common degree-three divisor of $w$.
The function \texttt{nonlinear\_witnesses} forms the graph by adding
one letter to each $q$, grouping equal sums and adding one more letter.
\begin{center}
\begin{tabular}{@{}ccll@{}}
\toprule
Projection & $w$ & One component & Remaining vertices\\
\midrule
$9\to8$  &$(1,2,2,2,2,3,0,7,6)$   &$7$   &$19,23$\\
$10\to9$ &$(2,1,1,1,3,3,1,6,6,4)$ &$0,6$ &$11$\\
\bottomrule
\end{tabular}
\end{center}
The free module on the monomials $X^q$ has one basis vector per
vertex in multidegree $w$, each mapping to $X^w$. Its relations
are the sum-zero space. Products of degree-three relations span
exactly the edge differences, whose sums vanish separately on each
component. There are no degree-two relations among the distinct
generators. Hence each disconnected graph gives a minimal first
syzygy in degree four over every field. The graded isomorphism
\eqref{eq:map} transfers this obstruction to the projection kernel.
This proves the last assertion of Theorem~\ref{thm:three}.
\end{proof}

The three heights therefore suffice for the quadratic presentations.
The two lifts in Section~\ref{sec:tower} achieve linear resolutions
after first passing to the smaller configuration $R$.

\section{An obstruction on the affine cube}\label{sec:cube}

We allow the cutting plane to depend on every previous choice.
Consider a finite binary tree starting from the basis configuration
of a matroid. Each internal node has a proper admissible cut in
the sense of Proposition~\ref{prop:split}. Both strict sides are
nonempty and the two children keep all letters on their respective
closed sides. We require each leaf algebra to be Koszul over the
given field and to satisfy at least one of the following conditions.
\begin{enumerate}
\item[(i)] It admits a Koszul filtration by single-variable
deletions in its own letters.
\item[(ii)] It admits a tower as in Section~\ref{sec:three} with
at most two nonredundant heights and a quadratic Gr\"obner basis
at the top.
\end{enumerate}
The separate requirement of Koszulness matters in (ii), as the
syzygy calculation above illustrates. We allow any proof of it.

\begin{theorem}\label{thm:cube}
Over every field, no matroid with an $\AG(3,2)$ minor admits such
a tree.
\end{theorem}

\subsection{Restriction to a face}
Every node of such a tree is Koszul by induction using
Proposition~\ref{prop:split}. For any face of the root configuration,
intersect the letters at each node with that face. A pair on the
face has all its representations there, so admissibility persists.
If the restricted cut is no longer proper, keep a child containing
the entire restriction. At a leaf the face ring is a graded
algebra retract, given by killing the letters off the face.
It is Koszul by Lemma~\ref{lem:retract}. The tower condition
restricts by the face argument of Section~\ref{sec:three}.

For a variable filtration intersect each set of variables with the
face. If a deletion removes an outside letter, follow the smaller
set until an inside letter is deleted or the set becomes empty.
For a deletion of an inside letter, intersection commutes with
taking the colon. Indeed a product of a face monomial and this
letter belongs to the smaller ideal precisely when it has a
representation using one of the smaller set's face letters.
The intersected family therefore satisfies \eqref{eq:delete}.
This proves restriction of the whole tree to faces and hence to
matroid minors.

Neither $D$ nor its dual is a possible leaf. For (ii) this is
Theorem~\ref{thm:three}. For (i), consider any two-variable step
with retained variable $j$ and deleted variable $i$. Compute the
variable part $C$ of the colon and require every degree-two
monomial of the colon to be divisible by a member of $C$.
Of the $28\cdot27=756$ choices, 504 fail. The remaining 252 all
give six variables in $C$. For each such $C$ the routine
\texttt{fano\_monomial\_obstruction} recursively tries every
deletion from $C$ down to the empty set, imposing just the same
degree-two test for each deletion against its retained set.
No path succeeds. In a filtration there must be a two-variable
step, and its colon must itself admit such a path. Duality preserves
the calculation.

\subsection{The possible cuts of the Fano faces}
For a configuration of affine dimension $d$, a proper admissible
cut has its zero letters spanning the entire $(d-1)$-dimensional
section affinely. To see this even for an irrational normal,
first take convex combinations with rational coefficients on the
strictly positive side. Clearing denominators and replacing mixed
pairs puts each point in the convex hull of the nonnegative letters.
Such combinations are dense in the closed positive part, since one
can first perturb toward a strictly positive letter. The hull is
closed. At a point of the section any representation in this hull
uses only zero letters. Properness gives the asserted dimension.

Both $D$ and $R$ have rank seven and lie on $\sum x_i=3$.
An affine cutting form on this hyperplane has a linear extension
in the seven coordinates. Its zero letters must span rank six.
Starting with the space of all forms, \texttt{zero\_planes}
intersects with column annihilators in every way that lowers
dimension, down to dimension one. With basis $b_i$ and evaluations
$u_i$ on the chosen column, take a pivot $u_p\ne0$ and use the
basis $u_p b_i-u_i b_p$ for $i\ne p$, dividing by common factors.
Normalize each final vector to primitive integral coordinates with
first nonzero entry positive. This considers every possible normal
up to sign and scale.

For each proper cut test admissibility on pair fibres. Next, in
each child require the common-letter graph of every cubic fibre
to be connected. This is necessary for quadratic generation and
hence for Koszulness, as in Section~\ref{sec:limits}. The results
of \texttt{pair\_cuts} are as follows.
\begin{center}
\begin{tabular}{@{}crrr@{}}
\toprule
Letters & Normal directions & Proper and admissible & Pass both cubic tests\\
\midrule
$D$&3339&84&21\\
$R$&1785&33&12\\
\bottomrule
\end{tabular}
\end{center}
On $D$ the 21 surviving pairs of children are exactly those cut
by $x_j+x_k=1$. Their zero letters determine the planes uniquely.
The same list applies on the dual by complementation.

On $R$ each of the twelve remaining cuts has a child with
off-diagonal bar homology. We give the direct check for the
configuration algebras of the children. This avoids any assumption
about generation of an Ehrhart ring. Use the two degree-five
rows from Section~\ref{sec:limits}, with respective masks and
exponents
\[
 (9211534,2230224),\qquad (15790304,2103333).
\]
In each case \texttt{bar\_defect} starts from all ordered
factorizations into generators and forms the successive sets of
adjacent merges. This enumerates all bar words by refinement.
The chain dimensions from length five to length one are
\[
 960,\quad1608,\quad774,\quad100,\quad1.
\]
Fraction-free elimination gives top boundary rank 932 over $\Q$,
hence rank at most 932 over every field. The nullity is at least
28 and the alternating sum is 27. For each remaining cut,
\texttt{split\_obstructions} finds a child which, after one of the
eight relabellings preserving $R$, contains one displayed support
and admits no factorization of its exponent using an extra letter.
It checks this last condition over all multisets of five letters
of $R$. The entire bar complex at the exponent is unchanged.
Thus $R$ has no proper admissible cut with two Koszul children.

\subsection{From the facets to the cube}
\begin{proof}[Proof of Theorem~\ref{thm:cube}]
It suffices to consider the cube itself. Index its points by
$0,\ldots,7$ in $\F_2^3$. Four distinct points are affinely
independent exactly when their xor is nonzero. There are 56 bases,
closed under complementation. On $x_i=1$, translation by $i$
and omission of the origin identify the facet with $D$. The
opposite facet $x_i=0$ is a copy of the dual. In particular the
cube cannot be a leaf.

A root cut must have opposite strict signs on some coordinate
facet. Otherwise each pair of strictly opposite bases disagrees
in every coordinate, so its members are complementary. Fixing
one member determines the other. All remaining 54 letters must
be zero, yet for each complementary pair those 54 span rank
eight, as checked in \texttt{affine\_cube}.

On a straddled facet $x_i=s$ the cut must restrict to one of the
21 pair planes. After a change of scale and sign its form there is
$x_j+x_k-1$, with $i,j,k$ distinct. The facet spans its affine
slice of the degree hyperplane, so the only freedom is an additive
constant on $x_i=1-s$. The full section has rank seven, whereas
the zero letters on the first facet have rank six. A zero on the
opposite facet forces this constant to be $-1,0$ or $1$. Thus
it suffices to test the forms
\[
 x_j+x_k-1+\delta\,\one_{\{x_i\ne s\}},
 \qquad \delta\in\{-1,0,1\},
\]
where the indicator on the vertices is $x_i$ or $1-x_i$.
Testing admissibility and the pair-plane restriction on every
straddled facet leaves exactly the 28 pair cuts.

The affine group acts doubly transitively on the points, and
complementation exchanges the children. Consider the 44-letter
child $A_0$ with $x_0+x_1\le1$. It contains the entire dual Fano
facet $x_0=0$, so it cannot be a leaf. For each $i=2,\ldots,7$
its face $x_i=1$ is a copy of $R$, since after translation the
pair cut is carried to the defining cut of $R$ by a binary linear
permutation. A successful further cut cannot straddle any of
these six faces.

Consequently any two strictly opposite letters in $A_0$ have
disjoint supports on $\{2,\ldots,7\}$. Each support has size at
least three, so they must be complementary triples. Fixing one
letter of each sign now forces every strict letter to have one
of those two triples. For every such pair the remaining letters
span rank eight, by integer elimination in \texttt{affine\_cube}.
The cutting form cannot vanish on all of them. This excludes
the last possible cut and finishes the proof.
\end{proof}

Theorem~\ref{thm:cube} permits arbitrary depth of splitting before
the lifts. It leaves open the effect of splitting after a lift, of
longer towers, and of filtrations using general linear forms.
In particular it gives no failure of Koszulness for the cube.

\section{Further checks and open questions}\label{sec:scope}

The two conclusions about $F_7$ concern different presentations.
The two-lift argument on $R$ proves Koszulness of the original
algebra after gluing. The three-height minimum concerns a quadratic
order on a larger monoid with all 28 letters retained. Neither
argument gives a quadratic order in the original Fano variables.
Theorem~\ref{thm:main} also gives no converse to passage to a
minor. In particular the Koszulness of a matroid with a Fano minor
requires an argument for the larger configuration.

\subsection{Other orders and pair lifts}
For comparison the verifier uses thirteen configurations, with
ground-set conventions specified by \texttt{catalog} following
\cite{Sage}. In the table, $m$ counts the bases, $s$ counts strict
mixed pairs for a cut $x_i+x_j=1$, and $q$ counts distinct lower
endpoints for the height of Corollary~\ref{cor:pair}. The ranges
give the extrema as the ground pair varies. The last column gives
the coefficient $f_N$ of the verified clique polynomial on $N$
ground elements. A dash means no positive order is supplied.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Configuration & $m$ & $s$ & $q$ & $f_N$\\
\midrule
$F_7$ &28&32&25&--\\
Non-Fano &29&32--40&25--29&242\\
V\'amos $V_8$ &65&156--210&95--115&2316\\
$\AG(3,2)$ &56&144&91&--\\
$P_8$ &60&144--169&89--100&2216\\
$L_8$ &62&169--225&99--121&2256\\
$R_8$ &58&144--169&91--99&2176\\
$Q_8$ &59&144--182&91--104&2196\\
$F_8$ &58&144--169&91--100&--\\
$T_8$ &59&144--169&91--100&--\\
Pappus &75&186--224&115--131&4104\\
Non-Pappus &76&186--231&115--134&4125\\
$\AG(2,3)$ &72&180&113&--\\
\bottomrule
\end{tabular}
\end{center}
In all 374 pair tests the set of lower endpoints is exactly the
set of sums of strict mixed pairs in the lift. The verifier also
checks fixed-coordinate faces in both orientations. On seven
remaining points a family of 28 triples in which each pair occurs
four times has seven missing triples covering each pair once.
These form the Fano plane. Indeed the triples through one point
give a matching on the other six. Each remaining triple chooses
one element of each matched pair, with all two-coordinate
projections bijective, forcing a parity class up to relabelling.
This test gives four Fano fixings in $F_8$ and sixteen in $\AG(3,2)$.
The lower bound of Theorem~\ref{thm:three} applies to both.

The weights for $P_8,V_8,L_8,Q_8,R_8$ in \texttt{frontier.json}
are relabellings of witnesses \texttt{c150}, \texttt{c380},
\texttt{c237}, \texttt{c122}, \texttt{c097}, respectively, from
the archive accompanying \cite{Backman,Archive}. The non-Fano
order supplies another check of a known case \cite{Hayase}.
All eight orders, including those of Theorem~\ref{thm:pappus},
are checked on their full configurations by the counting argument
of Section~\ref{sec:pappus}.

\subsection{Two failed orders}
The weights in \texttt{controls.json} have unique pair minima but
produce two excess normal cubics on $T_8$ and fifteen on $\AG(2,3)$.
For $T_8$ use the ternary matrix $[I_4\mid J_4-I_4]$ with $J_4$
all ones, and label the columns $a,\ldots,h$. The collisions are
\[
 (8,18,27)\ \sim\ (11,16,26),\qquad
 (11,35,54)\ \sim\ (18,36,45).
\]
They occur on the face $x_h=1$, $x_d=0$. Each triple is normal
for the quadratic reductions, and the two sides of each collision
have the same exponent.

There is a further obstruction for this particular order. In the
full monomial initial algebra, keep just letters $0,8,18,27$,
labelled $y,u,v,w$ in that order. The resulting algebra and its
quotient on the indicated face are respectively
\[
 U=k[y]\times_k H,\qquad H=k[u,v,w]/(uvw).
\]
Indeed the three cross products with $y$ are nonminimal and
$uvw$ costs more than its displayed alternative. All pairs among
$u,v,w$ are least. To exclude any further initial generators it
suffices to consider powers of at most two of these letters.
Their bases $abeh,acfh,aegh$ meet pairwise in $2,3,2$ elements.
Fixing their common and absent coordinates leaves either a forced
pair of singletons or two complementary edges on four points.
In the latter case take multiplicities $m\ge n$ of the edges.
Any representation uses at least $m-n$ copies of the first edge,
by counting incidences at its two endpoints. After removing those
copies the four degrees agree, so opposite edge multiplicities
agree. The remainder decomposes into perfect matchings. The original
matching is uniquely cheapest. This proves the claim, since powers
of $y$ are also forced.

Now $(y)\cong k[y](-1)$ over $U$, and the kernel of $U\to k[y]$
is $H_+$. The two long exact sequences give
\[
 \Tor^U_3(H,k)_4 \cong \Tor^U_2(k[y],k)_3
 \cong \Tor^U_1(H_+,k)_3.
\]
The last group contains $\Tor^H_1(H_+,k)_3\cong\Tor^H_2(k,k)_3$
as a summand by the split module bar complex for $U\to H$.
The minimal cubic makes this group nonzero. Restricting a monomial
algebra to a subset of its variables is a retraction. Here the
retraction and section also restrict the face quotient to $H$, so
the same relative class survives for the full initial algebra.
This calculation concerns only the degeneration.

Thus these two failed orders leave the quadratic triangulation
questions for $T_8$ and $\AG(2,3)$ in \cite[Open Problems~6.3
and 6.4]{Backman} undecided. More generally,
Proposition~\ref{prop:split}, Theorem~\ref{thm:lift} and
Theorem~\ref{thm:relax} give sufficient steps in a proof of
Koszulness. To settle \cite[Open Problem~6.1]{Backman} by such
steps one would need a terminating construction for every matroid
with all linearity conditions verified. Theorem~\ref{thm:cube} excludes one restricted class of binary splits.
General Koszulness for matroid base rings and generation of $I_M$ by
quadrics in arbitrary rank remain open.

\clearpage
\appendix
\section{Orders, quadratic steps and verification}\label{app:data}

Run \texttt{python -B verify\_certificates.py} with the six data
files beside the script. Python 3.11 or later suffices. The script
uses the standard library and integer arithmetic. No search solver
is needed. For the main result the relevant calls are
\texttt{fano\_counts}, \texttt{left\_proof}, \texttt{check\_forms}
and \texttt{projection\_proof}. The additional \texttt{prefix\_cover}
checks the left colons by the second recursion. The shuffle signs
are also tested through total word length eight.

\subsection*{The two lifts on the right}
The next two arrays specify all fourteen orders and the two
sequences of colon tests in Section~\ref{sec:tower}. Indices for
letters, costs and masks start at zero. In the first array read
down each column to obtain the costs on the 24 letters in the order
of \eqref{eq:heights}. The letters $T$ and $B$ in a subscripted
heading designate the lifted configuration on which to use that
order. The columns are the rows of \texttt{T\_HEIGHTS} and
\texttt{B\_HEIGHTS} in \texttt{fano\_data.json}. These are costs
for comparing monomials, independent of the height coordinates
defining the monoids.

\begin{center}
\small
\setlength{\arraycolsep}{3.5pt}
$\begin{array}{@{}r@{\quad}*{8}{r}@{\quad}*{6}{r}@{}}
\toprule
 i & T_0&T_1&T_2&T_3&T_4&T_5&T_6&T_7 & B_0&B_1&B_2&B_3&B_4&B_5\\
\midrule
0 & 6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & -21 & -14 & -7 & -7 & -9\\
1 & -11 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & -6 & -70 & -17 & 1 & -4 & -4\\
2 & 4 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & -30 & -25 & 10 & 6 & 8\\
3 & 1 & -5 & -5 & -4 & -4 & -3 & -4 & -15 & 2 & 41 & 18 & 6 & 9 & 11\\
4 & 1 & 1 & 1 & 2 & 2 & 1 & 1 & 1 & 7 & 12 & 4 & -11 & -1 & -7\\
5 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
6 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
7 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & -8 & -16 & 5 & 12 & 2 & 6\\
8 & -4 & -23 & -2 & -51 & -65 & -8 & 14 & 2 & 0 & -37 & -24 & -7 & -12 & -14\\
9 & -15 & -13 & -3 & -16 & -20 & -8 & 2 & -6 & -9 & 0 & 0 & 0 & 0 & 0\\
10 & -2 & -9 & -1 & -18 & -22 & -10 & 1 & -3 & -3 & -25 & -15 & 2 & -9 & -8\\
11 & -10 & -22 & 0 & -45 & -73 & -20 & 9 & -12 & 0 & 0 & 0 & 0 & 0 & 0\\
12 & -2 & -22 & -3 & -23 & -33 & 6 & 16 & 6 & -3 & 0 & 0 & 0 & 0 & 0\\
13 & -1 & -19 & 4 & -45 & -67 & -7 & 15 & 1 & 2 & -4 & -1 & -1 & -4 & -7\\
14 & -3 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & -4 & 25 & 15 & -2 & 2 & 5\\
15 & 0 & -8 & 9 & -20 & -32 & -11 & 6 & -1 & 0 & 0 & 0 & 0 & 0 & 0\\
16 & -10 & -4 & -5 & -6 & -4 & -3 & -3 & -3 & -3 & -29 & -16 & 0 & -3 & -6\\
17 & -1 & -2 & -4 & -2 & 8 & -2 & -2 & -1 & -1 & -46 & -29 & 5 & -10 & -12\\
18 & -14 & -5 & -6 & -12 & -16 & -1 & -1 & -10 & -4 & 25 & 14 & 5 & -1 & -1\\
19 & 0 & -2 & -3 & -2 & -2 & -2 & -3 & -9 & 0 & 12 & 2 & 11 & 5 & 7\\
20 & 0 & 6 & 6 & 8 & 14 & 4 & -1 & 0 & 0 & 0 & 0 & 0 & 0 & 0\\
21 & 0 & -1 & -4 & -2 & -2 & 3 & 4 & 1 & 0 & 0 & 0 & 0 & 0 & 0\\
22 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 4 & 0 & 4 & 0 & -1\\
23 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 46 & 28 & 2 & 0 & 0\\
\bottomrule
\end{array}$
\end{center}

In \texttt{fano\_data.json} the left rows specify a mask and a
deleted index. The projection rows specify an endpoint index, a
mask and a cost index. For each projection number the lower
endpoints from zero by their first representative. The final
\texttt{T\_STEPS} row has endpoint index $-1$ and specifies the
extra marked quotient. Cost index $-1$ in \texttt{B\_STEPS}
invokes that quotient.

Read the two halves of the next array separately, from top to
bottom. Each row gives a pair $p$ representing a lower endpoint,
a pair $p'$ representing the exponent one step higher, the mask
$m$ of the variable colon, and the cost column $c$ for that mask.
We take the lexicographically first pair at each endpoint. The
entry $T_7$ on the right is the quotient transferred by
Corollary~\ref{cor:transfer}. For example the first $T$ step
compares $(6,21)$ with $(7,20)$. The second has mask
$192=2^6+2^7$, so one counts the cliques avoiding letters 6 and 7
under cost $T_1$.

\begin{center}
\small
\setlength{\arraycolsep}{4pt}
$\begin{array}{@{}ccrc@{\qquad}ccrc@{}}
\toprule
\multicolumn{4}{c}{T\to B} & \multicolumn{4}{c}{B\to R}\\
\cmidrule(lr){1-4}\cmidrule(lr){5-8}
p&p'&m&c&p&p'&m&c\\
\midrule
(6,21) & (7,20) & 0 & T_0 & (7,22) & (5,23) & 0 & B_0\\
(4,21) & (5,20) & 192 & T_1 & (1,22) & (0,23) & 6332576 & B_1\\
(4,18) & (0,23) & 6303904 & T_2 & (7,19) & (3,23) & 7549217 & B_2\\
(4,16) & (0,20) & 15509672 & T_2 & (6,22) & (4,23) & 2427563 & B_2\\
(1,4) & (0,6) & 16711680 & T_2 & (2,22) & (4,19) & 11883202 & B_2\\
(4,11) & (0,15) & 11862082 & T_3 & (2,13) & (0,15) & 16711680 & B_2\\
(4,9) & (0,14) & 16754758 & T_4 & (2,5) & (3,4) & 16722176 & B_3\\
(1,5) & (0,7) & 9486416 & T_4 & (2,7) & (3,6) & 16720177 & B_3\\
(1,22) & (7,17) & 9457785 & T_4 & (1,15) & (3,14) & 16712023 & B_3\\
(1,21) & (7,16) & 14337149 & T_4 & (6,13) & (5,14) & 16715535 & B_3\\
(1,15) & (7,10) & 7536689 & T_5 & (2,12) & (0,14) & 15509672 & B_3\\
(1,13) & (7,8) & 16761913 & T_6 & (2,11) & (3,10) & 15757552 & T_7\\
 & & &  & (2,8) & (0,10) & 16578792 & B_4\\
 & & &  & (1,13) & (3,12) & 14337108 & B_4\\
 & & &  & (1,11) & (3,9) & 16446580 & B_5\\
 & & &  & (1,8) & (0,9) & 16706812 & B_5\\
\bottomrule
\end{array}$
\end{center}

\subsection*{The unsplit configuration}
Number the original 28 bases from zero as in Section~\ref{sec:cut}.
For type 20 take value one at indices $0,1,2,3$ and zero elsewhere.
For type 23 take value $-1$ at
\[
 5,6,7,10,11,13,15,20,23,25,27,
\]
value $-2$ at 22 and zero elsewhere. Type 28 changes only the
value at 14 to $-1$. Type 36 has value $-1$ at
$5,6,7,10,13,14,15,18,22,23,24,27$ and zero elsewhere.

For the unsplit example of Section~\ref{sec:three} the three added
coordinates in order on $D$ are as follows, one digit per letter.
\begin{center}
\begin{tabular}{@{}cl@{}}
\toprule
Coordinate & Values\\
\midrule
8 & \texttt{2222211122112111222212012121}\\
9 & \texttt{2222223221222232111121211101}\\
10 & \texttt{1111111111121111111110211212}\\
\bottomrule
\end{tabular}
\end{center}
The cost order at the top is
\[
 \begin{aligned}
 ({}&4,0,-1,0,5,-1,0,0,0,9,-5,-5,0,-4,\\
 &1,0,0,3,-2,0,4,16,-1,9,0,0,11,-4).
 \end{aligned}
\]
The three lists of forms in \texttt{three.json} are in increasing
order of the number of coordinates, with the coefficient of the
height to be dropped last in each row.

\subsection*{Proof formats and checks}
The signed literals on each line of \texttt{chart24.rup} end
with zero. The verifier rebuilds the starting formula before
checking these lines. In \texttt{ceiling.json} a record supplies
a second height if needed, the input clauses and the deductions.
Pair fibres are ordered by first occurrence in lexicographic pair
traversal. For each nonsingleton fibre, the comparison indices
traverse each first pair and then all different second pairs in
that order. Comparisons and earlier clauses are indexed from zero,
Boolean variables from one. The comparison files
\texttt{frontier.json} and \texttt{controls.json} give
costs in increasing lexicographic order of bases.

The program reports success only after the last assertion.
The option \texttt{--mutate} removes a required lower endpoint
for $B\to R$ and fails the divisibility check on the set
$\{7,22\}$. Optimized mode is rejected because it would disable
the assertions.

\end{document}